\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Counting states in conformal nets by measurements on separated caps},pdfauthor={Bodi Shaibat},
 pdfsubject={Mathematical physics. Proposed proof. Revision 1.1},
 pdfkeywords={conformal field theory, state counting, relative entropy, modular theory}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{example}[theorem]{Example}
\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Counting states in conformal nets by measurements on separated caps}{opening}
\begin{center}
{\LARGE\bfseries Counting states in conformal nets\\[3pt]by measurements on separated caps\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, revision 1.1\quad $\cdot$\quad 17 December 2026\par}
\end{center}

\begin{abstract}
Let $L$ generate time translations on the unit conformal cylinder. We
propose an upper bound on the rank of its spectral projection through
energy $E$ in a bosonic vacuum net. We assume a dilation-charge identity on two separated caps
with a single vector $q$ of finite cost $Q=\|(1+L)^{1/2}q\|$. In spacetime dimension
$D\ge4$ the bound on the logarithm of
the rank is $C_D[1+E(2+E+Q^2)]$. In $D=3$ the energy-dependent term carries
an additional factor $1+\log(2+E+Q^2)$. The proof compares the information that
several caps carry about a finite reference system. A local estimate on
the full algebra of two caps allows the comparison without assuming a
split inclusion, finite multiplicities or a thermal partition function.
We also give conditions under which a local stress tensor supplies the charge.
\end{abstract}
\tableofcontents

\Needspace{7\baselineskip}\section{The counting problem}\label{sec:problem}

How many orthogonal states can a conformal theory place below a fixed
energy on the sphere? Positivity fixes the direction of energy transfer
from the vacuum, but it leaves room for arbitrarily many species. To
obtain a uniform bound across theories one needs an input sensitive to
multiplicity. We take as input the cost of implementing part of a single
spacetime symmetry in vacuum matrix elements.

Entangle a reference of dimension $n$ with $n$ orthogonal states
below the cutoff. Two antipodal caps must together account for nearly
$2\log n$ when one adds the information available in each cap. A second
pair on a perpendicular axis bounds the information available in a
joint measurement of the first pair. For large $n$ the two caps would
have to carry much of the same information.

To bound this duplication we use two estimates. At a sufficiently small
radius the low-energy mixture is close to the vacuum on the entire
joint algebra. The charge identity makes that vacuum close to a product
of the two vacuum marginals. The required radius depends on energy
and on the charge cost, but is independent of $n$.

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 81T05. Secondary 46L60, 81P45.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research. OpenAI Codex
developed the arguments and drafted the manuscript. ChatGPT assisted with review,
editing and typesetting. The proof awaits independent specialist review.
\end{minipage}
\clearpage

\subsection{Geometry and assumptions}\label{sec:data}
Use natural logarithms and inner products linear in the second slot.
Write $D=d+1$ with $d\ge2$. On $\mathbb R\times S^d$ with unit spatial
radius set
\[
 O(x,r)=\{(t,y): |t|+\operatorname{dist}_{S^d}(y,x)<r\},
 \qquad M_x(r)=\mathcal M(O(x,r)).
\]
We call these double cones caps. In the flat chart centered at
$x$ the cap has flat radius $R=\tan(r/2)$. Its opposite pole is
$-x$. Here are the hypotheses on the net.

\begin{enumerate}
\item The bosonic net of von Neumann algebras is isotone, local and
covariant for a strongly continuous unitary representation of the
connected covering conformal group on $\mathcal H$. The invariant unit
vector $\Omega$ is cyclic in every open double cone. The flat
translations have spectrum in the closed forward cone and their invariant
vectors are multiples of $\Omega$. Write $\omega$ for the vacuum state.
\item With the future time special conformal generator $K$ and the flat
energy $H$, conformal time is implemented by $e^{itL}$, where
$L=(H+K)/2$ on smooth representation vectors and $H,K\ge0$. We use
geometric modular action on caps, in the convention
\begin{equation}\label{eq:modular}
 K_{M_x(r)}=-\log\Delta_{M_x(r),\Omega}
             =\pi(RH-R^{-1}K)
\end{equation}
in the chart at $x$. The generators on the right depend on the chart.
The modular group of the commutant has opposite generator. The vacuum
separates each cap used here by locality and cyclicity.
\item Each cap algebra is generated from its interior. We use bounded
elements localized strictly inside a cap and smooth in operator norm
under conformal conjugation. These generate the cap algebra weakly,
since convolution over sufficiently small group neighborhoods preserves
a prescribed margin and converges strongly with adjoints.
\end{enumerate}

Fix a pole $x$ and let $U_t=e^{itG}$ implement the flat dilation by
$e^t$ there. Write $\delta_t=\operatorname{Ad} U_t$ and
\[
 r(s)=2\arctan(e^{-s}),\qquad A_s=M_x(r(s)),\qquad C_s=M_{-x}(r(s)).
\]
The dilation multiplies $\tan(r/2)$ by $e^t$ at $x$ and by $e^{-t}$
at $-x$. Thus for smooth interior elements $a\in A_1$ and $c\in C_1$,
\[
 a_s=\delta_{-(s-1)}a\in A_s,\qquad c_s=\delta_{s-1}c\in C_s
 \qquad (s\ge1).
\]

\head{Separated charge assumption.}
There is a single vector $q\perp\Omega$ with
$Q=\|(1+L)^{1/2}q\|<\infty$ such that
\begin{equation}\label{eq:charge}
 \langle a_s^*\Omega,Gc_s\Omega\rangle
   =\langle\Omega,a_s c_s q\rangle-\langle q,a_s c_s\Omega\rangle
\end{equation}
for the above elements and all $s\ge1$. The sign convention for $G$
can be reversed by changing the sign of $q$. Since the caps shrink
with $s$, it suffices that the identity hold on all smooth interior
elements of the initial pair. The second pair of caps in the proof
needs no separate charge estimate.

\Needspace{15\baselineskip}\subsection{Result and scope}
\Needspace{5\baselineskip}
\begin{theorem}[Spectral counting bound]\label{thm:count}
Under the hypotheses of Section~\ref{sec:data}, including
\eqref{eq:charge}, put
\[
 F_E=\mathbf1_{[0,E]}(L),\qquad B=2+E+Q^2,\qquad
 h_D(B)=
 \begin{cases}
  1+\log B,&D=3,\\
  1,&D\ge4 .
 \end{cases}
\]
For every $E\ge0$ the projection $F_E$ has finite rank and
\begin{equation}\label{eq:main}
 \log\operatorname{rank} F_E\le C_D\bigl(1+EBh_D(B)\bigr).
\end{equation}
The constant depends only on the dimension in the specified geometry
and normalization.
\end{theorem}

We derive the bound for the size $n$ of an arbitrary finite orthonormal
family in $F_E\mathcal H$. This gives finite rank even if a continuous
part of the spectrum was initially allowed. At fixed $Q$, summing
over unit intervals then gives
$\operatorname{Tr}\exp[-t(1+L)^{2+\delta}]<\infty$ for every
$t,\delta>0$. When $D\ge4$ one can also take $\delta=0$ for sufficiently
large $t$. The estimate does not imply finiteness of
$\operatorname{Tr}e^{-tL}$.

\head{Origin of the charge.}
Here is a sufficient realization of \eqref{eq:charge}. On a common
dense domain containing $\Omega$, let $G=Q_x+Q_{-x}$ with symmetric
terms whose closures are affiliated with $C_1'$ and $A_1'$,
respectively. Use the indicated domain as a core for each closure.
Subtract vacuum expectations and set
$q=Q_x\Omega=-Q_{-x}\Omega$. Then $c_s\Omega$ belongs to the domain
of the closure of $Q_x$, with image $c_s q$. For $w$ in the common
domain,
\[
 \langle w,Gc_s\Omega\rangle
 =\langle w,c_s q\rangle+\langle Q_{-x}w,c_s\Omega\rangle .
\]
Smoothness gives $c_s\Omega\in\operatorname{Dom}G$. Approximate
$a_s^*\Omega$ in the graph of the closure of $Q_{-x}$ and use
$Q_{-x}a_s^*\Omega=-a_s^*q$ there. This proves \eqref{eq:charge}.

For example, suppose that the terms are spacetime smears of a local
stress current with a fixed time test and spatial partition across the
belt between the caps. Suppose also that their centered vacuum
two-point distribution is $C_T$ times a fixed distribution in this
normalization, including the smears differentiated along cylinder
time. Then $\|q\|^2+\|Lq\|^2\le c_D C_T$ by testing this distribution,
and hence $Q^2\le c'_D C_T$. This specialization requires both the
operator-domain conditions and the stated two-point control.
A Ward identity restricted to a few point fields does not supply
these assumptions.

\head{A multiplicity check.}
For $m$ independent copies with additive charges, $q$ in the product is
the sum of the $m$ tensors with one factor $q$ and all other factors
$\Omega$. Centering makes these tensors orthogonal also for the
quadratic form of $1+L_{\rm tot}$. The squared cost becomes $mQ^2$.
If a single copy has a normalized nonvacuum eigenvector perpendicular
to $\Omega$ of energy $e$, the product has at least $m$ orthogonal
vectors at energy $e$. The dependence on the charge therefore matters
even at one fixed cutoff.

\head{Relation to earlier work.}
The geometric input is the conformal modular action studied by
Brunetti, Guido and Longo~\cite{bgl}. For a different route to spectral
conditions through nuclearity and thermal states see Buchholz,
D'Antoni and Longo~\cite{bdl}. Our treatment of small regions is
motivated by Xu's low-energy measurement estimate~\cite[Appendix D.2]{xu}.
The one-cap argument also appears in the companion paper
\emph{Point fields from conformal nets in three or more dimensions}.
We include its proof because here the estimate must hold on the entire
unit ball of a joint algebra, with no restriction on tensor rank. The nested-region inequality is
the finite-reference version of the free-entropy argument of Blanco
and Casini~\cite[eqs.~(20)--(21)]{bc}. The proposed step from that
inequality to a global count uses the quantitative product comparison
and the four-cap geometry below.

\Needspace{7\baselineskip}\section{Measurements in shrinking regions}\label{sec:small}
Put
\[
 p_d(r)=
 \begin{cases}
  \sqrt{r(1+|\log r|)},&d=2,\\
  \sqrt r,&d>2 .
 \end{cases}
\]
Constants in local estimates may change from line to line. All choices
of fixed smooth test profiles below are made once in each dimension.

\Needspace{5\baselineskip}
\begin{lemma}[Two small caps]\label{lem:union}
Let $X$ be a contraction in the von Neumann algebra generated by one
or two caps of common radius $r$ at time zero. For sufficiently small
$r$ and every $\xi\in\operatorname{Dom}L^{1/2}$,
\begin{equation}\label{eq:small}
 |\langle\xi,(X-\omega(X))\xi\rangle|
 \le c_D\|\xi\|\,\|L^{1/2}\xi\|\,p_d(r).
\end{equation}
The constants are independent of the centers. In particular,
\begin{equation}\label{eq:offdiag}
 |\langle q,X\Omega\rangle|+|\langle\Omega,Xq\rangle|
 \le c'_D Q\,p_d(r).
\end{equation}
\end{lemma}

\begin{proof}
Take a self-adjoint contraction first. Normalize $\|\xi\|=1$ and set
$E_\xi=\|L^{1/2}\xi\|^2$. We have $H\le2L$ in form sense by positivity
of $K$ on smooth vectors and the form core for $L$. One can obtain
the core by time smoothing and approximating the input by group-smooth
vectors before removing the smoothing. By the forward spectrum,
\begin{equation}\label{eq:translate}
 \|(U(z)-1)\xi\|\le c\sqrt{E_\xi |z|}
\end{equation}
for a flat translation by $z$. Indeed
$|e^{ip\cdot z}-1|^2\le c p^0 |z|$ on the spectral cone. This also
holds on the whole orbit of $\xi$ under spatial rotations of the sphere.

\head{Spatial averaging.}
Choose a chart with its omitted pole a fixed angular distance from
all centers. The caps lie in flat double cones of radii $c_D r$
with bounded centers $x_i$ at time zero. Let $X_0$ be the flat
spacetime translation average of $X$ with a nonnegative smooth bump
of integral one and radius $r$. For a real compactly supported smooth
function $f$ on $\mathbb R^d$ put
\[
 B_f=\int f(y)\,\alpha_{(0,y)}(X_0)\,d^dy,
\]
where $\alpha$ denotes the flat translation action. Weak integrals
suffice. Differentiating the smoothing kernels gives norm derivatives.

For $P_j$ a spatial momentum component, take $T=H\pm P_j\ge0$.
The second derivative of
$\langle e^{iu B_f}\xi,T e^{iu B_f}\xi\rangle$
is bounded above by $\|[B_f,[T,B_f]]\|$. Nonnegativity for both
signs of $u$ gives
\begin{equation}\label{eq:kick}
 |\langle\xi,i[T,B_f]\xi\rangle|^2
 \le 2\langle\xi,T\xi\rangle\,\|[B_f,[T,B_f]]\|.
\end{equation}
First use vectors in the generator domain, which is preserved by the
exponential since the first commutator is bounded. Spectral truncation
then gives the form-domain statement.

Locality makes the double commutator integrand vanish unless the
spatial difference of the translates lies in
$\Gamma_r=\bigcup_{i,j} B(x_i-x_j,c'_D r)$. Outside this set
\emph{every} pair of constituent regions is spacelike, so the two
generated algebras commute. The derivative on the integrand costs
$c_D/r$ by smoothing. Thus
\[
 \|[B_f,[T,B_f]]\|
 \le \frac{c_D}{r}\int_{\Gamma_r}\!\!d^dz
                  \int |f(y)f(y+z)|\,d^dy
 \le c'_D r^{d-1}\|f\|_2^2 .
\]
Since $T\le2H$, subtracting the two first commutators in
\eqref{eq:kick} gives
\begin{equation}\label{eq:div}
 |\langle\xi,i[P_j,B_f]\xi\rangle|
 \le c_D\sqrt{E_\xi r^{d-1}}\,\|f\|_2 .
\end{equation}
No expansion of $X$ into simple products was used.

Choose smooth radial probability densities $a_r,b_R$ on space,
obtained by scaling fixed profiles to the ball of radius $r$ and the
annulus $R<|y|<2R$, respectively. Take $R\ge1$. The compactly
supported vector field
\[
 F(y)=\frac{y}{|S^{d-1}|\,|y|^d}
       \int_{|z|<|y|}(a_r-b_R)(z)\,d^dz
\]
has divergence $a_r-b_R$. It is smooth at zero. Integration of
$u^{1-d}$ from $r$ to $2R$ and the linear bound $O(|y|r^{-d})$
inside the ball give
\[
 \|F\|_2^2\le c_D
 \begin{cases}
  1+\log(R/r),&d=2,\\
  r^{2-d},&d>2.
 \end{cases}
\]
Apply \eqref{eq:div} to the components of $F$ and integrate by parts.
Remove the spacetime smoothing and the initial small spatial average
in expectation using \eqref{eq:translate}. For $R$ fixed or $R=1/r$
the result is
\begin{equation}\label{eq:average}
 \left|\langle\xi,X\xi\rangle-
 \int b_R(y)\langle\xi,\alpha_{(0,y)}(X)\xi\rangle\,d^dy\right|
 \le c_D\sqrt{E_\xi}\,p_d(r).
\end{equation}

\head{One cap.}
Center it at the chart origin. For sufficiently large fixed $R$,
each translated diamond in the annulus lies in a cylinder cap of
radius at most $r/2$ centered at time zero. Indeed the scale of the
flat-to-spherical map at spatial $y$ is $2/(1+|y|^2)$ at time zero.
The cylinder null coordinates $2\arctan(t\pm|y|)$ give the same
$O(R^{-2})$ bound on radial and time derivatives throughout the
diamond, and stereographic projection gives this bound in transverse
directions.

For the iteration we need a zero-radius limit. A bounded observable
in the intersection of shrinking cap algebras at a point is scalar.
To see this, take a self-adjoint element $Y$ there. Its vacuum
commutator with its flat translate is bounded by $2\|Y\|^2$ and
vanishes for $|\mathbf y|>|t|$. Test with
$g(\mathbf y)\partial_t f_\epsilon(t)$, where $g$ is a real
Gaussian centered at zero and $f_\epsilon(t)=\epsilon^{-1}f(t/\epsilon)$
for a smooth, compactly supported, even autocorrelation of integral
one. The resulting bound is $O(\epsilon^{d-1})$. In spectral
variables the modulus of the integral equals
\[
 2\int p^0\,\widehat f(\epsilon p^0)\,\widehat g(\mathbf p)\,
             d\mu_{Y\Omega}(p)
\]
with the unnormalized Fourier transform. The integrand is
nonnegative. Fatou's lemma and $d>1$ imply that $Y\Omega$ has zero
energy. Uniqueness of the translation-invariant vector and separation
give the assertion.

Take the supremum of centered expectations over self-adjoint
contractions in the cap at the origin and over the compact rotation
orbit of the fixed vector $\xi$. It tends to zero as $r\downarrow0$
by weak operator compactness, nestedness and the scalar intersection
just proved. The orbit can first be replaced by a finite norm net.
Rotate translated centers back to the origin in \eqref{eq:average}.
The supremum at $r$ is bounded by the one at $r/2$ plus the displayed
error. The sum of the errors over dyadic radii is bounded by
$c_D\sqrt{E_\xi}p_d(r)$, uniformly in the chosen orbit.

\head{Two caps.}
Use $R=1/r$ in \eqref{eq:average}. The two translated regions now
lie inside one cylinder cap of radius $c_D r$ about the omitted pole.
In fact the spatial radii in the translated regions are at least
$R/2$ and the flat times are $O(r)$, so both null coordinates are
within $O(1/R)$ of their limiting values at the pole. Apply the
one-cap estimate inside the integral and use vacuum invariance.
Taking the two Hermitian parts and restoring the norm of $\xi$
proves \eqref{eq:small}. Polarize the centered form on $\Omega$ and
$q/\|q\|$ for $q\ne0$ to obtain \eqref{eq:offdiag}.
\end{proof}

\Needspace{7\baselineskip}\section{From the charge to a joint product comparison}\label{sec:product}

Fix $s\ge1$ and abbreviate $A=A_s$, $C=C_s$. There are two ways to
represent the pair. On $\mathcal H$ the elementary tensors act by
multiplication. On $\mathcal H\otimes\mathcal H$ they act spatially.
To compare states without identifying the two algebras, set
\begin{equation}\label{eq:joint}
 \mathcal B_s=
 \{ac\oplus(a\otimes c):a\in A,\ c\in C\}''
 \ \subset B\bigl(\mathcal H\oplus(\mathcal H\otimes\mathcal H)\bigr).
\end{equation}
Here and below the spatial tensor product of von Neumann algebras is
written $\overline\otimes$. The coordinate maps
\[
 \pi:\mathcal B_s\longrightarrow A\vee C,\qquad
 \pi_{\rm sp}:\mathcal B_s\longrightarrow A\overline\otimes C
\]
are normal surjections. Each map is an isomorphism on a central
summand and vanishes on its complement. Their restrictions to the
single-cap diagonal copies, such as
$a\mapsto a\oplus(a\otimes1)$, are normal isomorphisms onto the
corresponding copies.

\Needspace{5\baselineskip}
\begin{proposition}[Joint norm estimate]\label{prop:mix}
Let $\rho$ be a finite convex mixture of unit vector states of mean
conformal energy at most $E$ each. With $r=r(s)$ sufficiently small,
\begin{equation}\label{eq:product}
 \big\|\rho\circ\pi-
      (\omega_A\otimes\omega_C)\circ\pi_{\rm sp}\big\|_{\mathcal B_s^*}
 \le c_D(\sqrt E+Q)p_d(r).
\end{equation}
\end{proposition}

\begin{proof}
Lemma~\ref{lem:union} bounds the difference between
$\rho\circ\pi$ and $\omega\circ\pi$ by the first term. We compare
the latter to the spatial product along the dilation flow.

Use the norm closures $\mathcal A_0,\mathcal C_0$ of the smooth
interior algebras in $A_1,C_1$ and put
$\mathcal T=\mathcal A_0\otimes_{\max}\mathcal C_0$.
The maximal tensor norm bounds all representations by commuting
copies. In particular the maps
\[
 \pi_u(a\otimes c)=a_u c_u,\qquad
 \pi_{{\rm sp},u}(a\otimes c)=a_u\otimes c_u,\quad u\ge1,
\]
are contractive on this fixed algebra. Write
$\varphi_u=\omega\circ\pi_u$. The state
$\chi=(\omega\otimes\omega)\circ\pi_{{\rm sp},u}$ is independent of
$u$. For smooth generators, vacuum invariance gives
\[
 \varphi_u(a\otimes c)=
     \langle a^*\Omega,U_{2(u-1)}c\Omega\rangle .
\]
Differentiate and use \eqref{eq:charge}. For a finite sum $Z$ of
smooth elementary tensors the result is
\[
 \frac{d}{du}\varphi_u(Z)=
 2i\bigl(\langle\Omega,\pi_u(Z)q\rangle-
         \langle q,\pi_u(Z)\Omega\rangle\bigr).
\]
Every summand uses the same $q$. Thus \eqref{eq:offdiag} gives
\[
  \left|\frac{d}{du}\varphi_u(Z)\right|
       \le c_D Q p_d(r(u))\|Z\|_{\max}.
\]
Integrate before passing to the norm closure. Since $r(u)$ is
comparable to $e^{-u}$ for $u\ge1$,
\[
 \int_s^\infty p_d(r(u))\,du\le c_D p_d(r(s)).
\]
This proves convergence in functional norm as $u\to\infty$.

On an elementary tensor, keep $a$ fixed and move $c$ by the relative
dilation $\delta_{2(u-1)}$. The moved operator shrinks towards the
opposite pole. Every weak cluster point is scalar by the
point-intersection argument in Lemma~\ref{lem:union}, and its vacuum
expectation is $\omega(c)$. Therefore the norm limit is $\chi$.

Finally $\varphi_s-\chi$ factors through the image of
$\pi_s\oplus\pi_{{\rm sp},s}$ on $\mathcal T$. The norm of the induced
functional is the same by the quotient norm. This image is weakly
dense in $\mathcal B_s$ by interior generation on each leg. The two
states on $\mathcal B_s$ are normal, so Kaplansky density transfers
the bound to its unit ball.
\end{proof}

The use of the maximal norm during integration and the quotient at the
end is essential to this proof. A bound on individual products
$\omega(ac)-\omega(a)\omega(c)$ would not yield
\eqref{eq:product} by summing over a tensor decomposition.

\Needspace{7\baselineskip}\section{A finite reference and nested regions}\label{sec:reference}

Let $\mathcal R=B(\mathbb C^n)$, $\tau$ its normalized trace and
$S=\log n$. For a normal state $\sigma$ on
$\mathcal R\overline\otimes M$ put
\begin{equation}\label{eq:J}
 J_M(\sigma)=D(\sigma\Vert\tau\otimes\sigma_M),
\end{equation}
where $D(\cdot\Vert\cdot)$ denotes Araki relative entropy~\cite{araki} and a
subscript on a state denotes restriction. In particular
$J_{\mathbb C}(\sigma)=D(\sigma_{\mathcal R}\Vert\tau)$.
We use monotonicity, the domination bound
$D(\sigma\Vert\zeta)\le\log c$ if $\sigma\le c\zeta$, and the
tensor-factor chain rule
\begin{equation}\label{eq:chain}
 D(\sigma_{XY}\Vert\alpha_X\otimes\beta_Y)=
 D(\sigma_X\Vert\alpha_X)+
 D(\sigma_{XY}\Vert\sigma_X\otimes\beta_Y).
\end{equation}
This is the conditional-expectation identity for the slice by
$\beta_Y$. See~\cite[Theorem 2.2]{lx} and
\cite[Section 5.1, (21) and (23)]{longorel} for the formulation
including nonfaithful states. All applications below involve
nonnegative terms, with finiteness established before subtraction.

\subsection{A continuity estimate independent of the physical algebra}

Pinching in a basis of the reference gives
$\sigma\le n^2\tau\otimes\sigma_M$. Indeed the pinching costs a factor
$n$ by averaging $n$ diagonal unitary conjugations, and each diagonal
functional is bounded by their sum $\sigma_M$. Consequently
$0\le J_M\le2S$.

For a binary mixture $\bar\sigma=\sum_i p_i\sigma_i$ with weights
$1-p,p$, write $h(p)=-p\log p-(1-p)\log(1-p)$ with the continuous
endpoint convention. Then
\begin{equation}\label{eq:defect}
 0\le\sum_i p_i J_M(\sigma_i)-J_M(\bar\sigma)\le h(p).
\end{equation}
To verify this, append a classical flag indexing the terms and compute
the entropy relative to the product of the flag distribution with
$\tau\otimes\bar\sigma_M$. Decompose first by keeping the physical
algebra and reference, then by keeping the flag and physical algebra,
using \eqref{eq:chain} and the direct sum formula. The difference on
the left of \eqref{eq:defect} is
\[
 \sum_i p_i D(\sigma_i\Vert\bar\sigma)
  -\sum_i p_i D((\sigma_i)_M\Vert\bar\sigma_M).
\]
It is nonnegative by restriction. The first sum is at most $h(p)$
by domination by the mixture.

For normal states $\sigma,\zeta$ put $\lambda=\frac12\|\sigma-\zeta\|$
and $c(u)=(1+u)\log(1+u)-u\log u$, with $c(0)=0$. For $\lambda>0$
write $\sigma-\zeta=\lambda(\sigma_+-\sigma_-)$ using the normalized
Jordan parts. Apply \eqref{eq:defect} to both decompositions of
\begin{equation}\label{eq:jordan}
 \frac{\sigma+\lambda\sigma_-}{1+\lambda}
 =\frac{\zeta+\lambda\sigma_+}{1+\lambda}.
\end{equation}
Since $(1+\lambda)h(\lambda/(1+\lambda))=c(\lambda)$, we get
\begin{equation}\label{eq:continuity}
 |J_M(\sigma)-J_M(\zeta)|\le2\lambda S+c(\lambda).
\end{equation}
This is the binary-mixture argument of Winter
\cite[Lemma 2]{winter}, applied with only the reference finite.

\subsection{A vector identity with support projections}

We need a modular energy identity even when the vector whose entropy
is measured fails to be separating. This occurs on adjoining a
spectator in a pure state. We give the argument to specify the
finiteness conditions.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pure}
Let $P$ be a von Neumann algebra with cyclic separating unit vector
$\eta$, and $\xi$ any unit vector. Suppose the spectral measure of
$\log\Delta_\eta$ in $\xi$ has finite absolute first moment and one of
$D_P(\xi\Vert\eta),D_{P'}(\xi\Vert\eta)$ is finite. Here vector
arguments denote the induced states. Then both entropies are finite
and
\begin{equation}\label{eq:pure}
 D_P(\xi\Vert\eta)-D_{P'}(\xi\Vert\eta)
   =\langle\xi,-\log\Delta_\eta\,\xi\rangle
\end{equation}
as a quadratic form.
\end{lemma}

\begin{proof}
We detail the support convention for the usual modular identity
\cite[Proposition 2.7]{hl}. Use the relative modular operator
$\Delta_{\eta,\xi}$ in the convention in which the Tomita map takes
$X\xi$ to $s_P(\xi)X^*\eta$ and is zero on
$\overline{P\xi}^{\,\perp}$. Here $s_P(\xi)$ projects onto
$\overline{P'\xi}$. Imaginary powers vanish on the kernel. Primed
operators refer to $P'$. Write
\[
 d(t)=\Delta_{\eta,\xi}^{it}\xi,\quad
 e(t)=\Delta_\eta^{it}\xi,\quad
 f(t)=(\Delta'_{\eta,\xi})^{-it}\xi .
\]
All three vectors have norm one. The partial cocycle
$u_t=\Delta_\eta^{it}\Delta_{\xi,\eta}^{-it}$ satisfies
\begin{equation}\label{eq:isom}
 u_t\xi=d(t),\qquad u_t f(t)=e(t).
\end{equation}
For the first identity use the reference change formula for the
cocycle in~\cite[Appendix A, (A.51)]{cf}, where the order of the two
vector indices on $\Delta$ is reversed from ours. In our convention
\[
 \Delta_{\eta,k}^{it}\Delta_{\xi,k}^{-it}
           =u_t\,s_{P'}(k)
\]
for $k=\eta,\xi$. Set $k=\xi$ and apply to $\xi$.
For the second, $(\Delta'_{\eta,\xi})^{-it}$ agrees with
$\Delta_{\xi,\eta}^{it}$ on its support by relative modular inversion
\cite[(A.23), (A.30)]{cf}. Thus $u_t$ is isometric on the span of
$\xi,f(t)$, which lies in its initial space $s_P(\xi)\mathcal H$.
See also~\cite[Section 2.2]{fa} for partial cocycles with the reversed
time convention.

Hence $\|d(t)-e(t)\|=\|\xi-f(t)\|$. The positive logarithmic tails
of both relative modular operators have finite first moment because
$\|\Delta_{\eta,\xi}^{1/2}\xi\|\le1$ and the commutant has the same
bound. Finiteness of the respective entropy is therefore equivalent
to absolute first-moment finiteness. For a spectral variable $z$,
\[
 \int_{\mathbb R}|e^{itz}-1|^2\,\frac{dt}{t^2}=2\pi|z|.
\]
Apply this identity by spectral calculus. The triangle inequality
transfers finiteness from $e$ and $f$ to $d$, or from $e$ and $d$
to $f$, by integrating squared distances to $\xi$.

The same first moments give $\|d(t)-\xi\|^2=o(|t|)$ and similarly
for $e,f$, by dominated convergence using
$|e^{itz}-1|^2\le 4|tz|$. Now \eqref{eq:isom} implies
\[
 \langle \xi,f(t)\rangle
  =\langle d(t),e(t)\rangle
  =\langle d(t),\xi\rangle+\langle\xi,e(t)\rangle-1+o(|t|).
\]
Differentiating scalar coefficients at zero gives
$iD_{P'}=iD_P+i\langle\xi,\log\Delta_\eta\,\xi\rangle$,
which is \eqref{eq:pure}.
\end{proof}

\subsection{The information gained between caps}

Take $n$ orthonormal vectors $v_i$ from $F_E\mathcal H$ and write
\[
 \Psi=n^{-1/2}\sum_{i=1}^n |i\rangle\otimes v_i,\qquad
 \rho=\frac1n\sum_{i=1}^n |v_i\rangle\langle v_i|,
 \qquad I_M=J_M(\Psi).
\]
The reference marginal is $\tau$, so $I_M$ is the mutual information
of the reference with $M$. A prime on a physical algebra denotes
its commutant on $\mathcal H$.

\Needspace{5\baselineskip}
\begin{proposition}[Nested information]\label{prop:nested}
For cap algebras $N\subset M$ with geometric modular action,
\begin{align}
 I_M+I_{M'} &= 2S,\label{eq:duality}\\
 0\le I_M-I_N &\le \operatorname{Tr}\rho(K_M-K_N).
 \label{eq:nested}
\end{align}
The same conclusions apply for $N\subset M$ when $M$ is the commutant
of a cap algebra, with the corresponding opposite modular generator.
\end{proposition}

\begin{proof}
We first explain the core used in the approximation. Vectors in a
bounded $L$ interval are group smooth. Indeed group-smooth vectors
are dense, and applying a smooth compact spectral cutoff in $L$
preserves group smoothness. Its time kernel is Schwartz and the
adjoint time action on the Lie algebra is bounded. On group-smooth
vectors each self-adjoint Lie generator $Y$ satisfies
$|\langle w,Yw\rangle|\le c_Y\langle w,Lw\rangle$.
To see the Lie algebra bound, the closed convex cone generated by
the adjoint orbit of the time element contains that element in its
interior. The orbit spans by simplicity of $\mathfrak{so}(2,D)$.
A supporting functional vanishing on the time element must vanish
on nearby orbit elements by averaging over compact adjoint time
and spatial rotations, whose common fixed space is the time line.
Analyticity gives vanishing on the orbit. This proves the asserted
interior property, and positivity on the orbit gives the form bound.

The adjoint time weights in the complexified Lie algebra are
$0,\pm1$ from its matrix representation. By conjugation each
component shifts spectral support by its weight on smooth vectors.
Polarization on the band enlarged by one then bounds
$\|Yw\|\le c'_Y(1+b)\|w\|$ for smooth $w$ supported through $b$.
Iterate on successively enlarged bands and take differences of
smooth approximants with a common slightly enlarged spectral cutoff.
All derivatives of their group orbits converge locally uniformly
by the adjoint matrices. This proves smoothness of the original
finite-energy vectors.

For now take orthonormal group-smooth components $v_i=a_i\Omega$
where $a_i\in N$ are bounded and smooth. On $M'$ and $N'$ the
physical state $\rho$ is dominated by
$(n^{-1}\sum_i\|a_i\|^2)\omega$. Introduce a second $n$-dimensional
reference with algebra $\mathcal R_0$ and consider
\[
 P=\mathcal R\overline\otimes M\otimes 1,\qquad
 \eta=n^{-1/2}\sum_i |i\rangle\otimes\Omega\otimes |i\rangle,
 \qquad \xi=\Psi\otimes |1\rangle .
\]
Here $\eta$ is cyclic and separating. Its modular generator acts
as $K_M$ on the physical factor and trivially on the reference pair.
The state on $P'=1\otimes M'\overline\otimes\mathcal R_0$ induced by
$\xi$ is a product with a pure spectator. Thus the commutant relative
entropy is $D_{M'}(\rho\Vert\omega)+S<\infty$. The modular expectation
has finite absolute first moment by smoothness. Lemma~\ref{lem:pure}
and the chain rule \eqref{eq:chain} give
\begin{equation}\label{eq:identity}
 I_M=S+\operatorname{Tr}\rho K_M-D_M(\rho\Vert\omega)
                                 +D_{M'}(\rho\Vert\omega).
\end{equation}
All terms are finite. Repeat with $M'$ in place of $M$, now using
finiteness on the other side. Since $K_{M'}=-K_M$, adding proves
\eqref{eq:duality}. Repeating for $N$ and subtracting gives the upper
bound in \eqref{eq:nested} by monotonicity on $N\subset M$ and
$M'\subset N'$. Monotonicity with the reference gives the lower bound.

For arbitrary finite-energy components, approximate each by
$a_i\Omega$ of the preceding kind in the smooth topology. In detail,
choose a cone with a margin inside the cap for $N$. A smooth group
approximate identity with small compact support converges on the
target in each fixed graph norm. At a fixed smoothing width, the
averaging map sends Hilbert norm continuously to all those graph
norms by differentiating the kernel. Approximate its input in
Hilbert norm using local cyclicity in the smaller cone. The averaged
vector is created by the averaged bounded operation, still localized
inside the cap. This order gives the required approximations.
At fixed $n$ orthonormalize by the inverse square root of the Gram
matrix, which tends to the identity. The modular forms converge by
geometric action and the information quantities by
\eqref{eq:continuity}. We pass to the limit in \eqref{eq:duality}
and \eqref{eq:nested} only. No limit of the individual local relative
entropies in \eqref{eq:identity} is needed.
\end{proof}

\Needspace{7\baselineskip}\section{Information shared by separated caps}\label{sec:shared}

Suppose $A,C$ commute and generate a von Neumann algebra $M$.
For states on $\mathcal R\overline\otimes M$ define
\[
 T(\sigma)=J_A(\sigma)+J_C(\sigma)-J_M(\sigma)-J_{\mathbb C}(\sigma).
\]
The final term allows for changes to the reference state. We shall
compare the physical state to an extension of a product marginal.
The latter need not have reference state $\tau$.

\Needspace{5\baselineskip}
\begin{lemma}[Continuity of the combined expression]\label{lem:T}
For $\lambda=\frac12\|\sigma-\zeta\|$ one has
\begin{equation}\label{eq:Tcont}
 |T(\sigma)-T(\zeta)|\le4\lambda S+4c(\lambda).
\end{equation}
If $M=A\overline\otimes C$ in its spatial realization and
$\zeta_M=\zeta_A\otimes\zeta_C$, then $T(\zeta)\le0$.
\end{lemma}

\begin{proof}
By restriction, $J_{\mathbb C}\le J_A,J_C\le J_M\le2S$.
Thus $T\in[-2S,2S]$ by grouping one positive and one negative
difference. For a binary mixture, \eqref{eq:defect} shows that the
absolute mixture defect of $T$ is at most $2h(p)$ since each sign
appears twice. Compare the two decompositions in \eqref{eq:jordan}.
The residual states cost at most $4\lambda S$ and the two defects
cost at most $4c(\lambda)$ together.

At product marginal, the chain rule on the reference and $C$ gives
\begin{align*}
 J_M(\zeta)-J_C(\zeta)
  &=D(\zeta_{\mathcal R A C}\Vert\zeta_A\otimes\zeta_{\mathcal R C})\\
  &\ge D(\zeta_{\mathcal R A}\Vert\zeta_A\otimes\zeta_{\mathcal R})\\
  &=J_A(\zeta)-J_{\mathbb C}(\zeta).
\end{align*}
Tensor factors are ordered naturally. The first equality uses the
product condition to write the second argument of $J_M$ as
$\zeta_A\otimes\tau\otimes\zeta_C$. This also establishes finiteness
of the displayed relative entropies.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}[Two classical records]
Let three $n$-level systems represent the reference and the two
regions. The equal mixture of $|i,i,i\rangle$, $1\le i\le n$, gives
$J_A=J_C=J_M=S$ and $J_{\mathbb C}=0$. Thus $T=S$.
Each region, read separately, carries all the classical information
about the label. Their joint marginal has norm distance
$2(1-1/n)$ from the product of its marginals, even though both
single-region marginals are exactly tracial. This is why an estimate
on each region separately would not suffice.
\end{example}

\Needspace{5\baselineskip}
\begin{lemma}[Changing the marginal]\label{lem:lift}
Let $\sigma$ be normal on $\mathcal R\overline\otimes M$ and let
$\chi$ be a normal state of $M$. There is a normal extension $\zeta$
of $\chi$ to $\mathcal R\overline\otimes M$ with
\[
 \tfrac12\|\sigma-\zeta\|\le\sqrt{\|\sigma_M-\chi\|}.
\]
\end{lemma}

\begin{proof}
In a standard form of $M$, let $u,v$ be the natural cone unit
vectors of $\sigma_M,\chi$. The Powers--St{\o}rmer inequality in
standard form~\cite{haa} gives
$\|u-v\|^2\le\|\sigma_M-\chi\|$.
Represent $\sigma$ by a unit vector $w$ in a normal representation
of the extension. Since the first leg is a full matrix algebra, this
representation acts on $\mathbb C^n\otimes\mathcal K$, with $M$
represented on $\mathcal K$. The map $Xu\mapsto Xw$ extends to an
intertwining isometry $V$ from $\overline{Mu}$ to
$\overline{Mw}$. Let $P$ project onto $\overline{Mu}$. This subspace
reduces $M$, so $P\in M'$ in the standard representation.

Add to $\mathcal K$ a copy of the standard Hilbert space of $M$ and
represent the desired extension by the vector
\[
             V Pv\ \oplus\ \bigl(|1\rangle\otimes(1-P)v\bigr).
\]
It has norm one and marginal $\chi$, since the two parts of $v$
belong to orthogonal reducing subspaces. Its distance from
$w\oplus0$ is $\|u-v\|$. Half the norm distance of the vector
states is bounded by this distance.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[Upper bound on shared information]\label{prop:overlap}
For $A=A_s,C=C_s$ assume the left side of \eqref{eq:product} is at
most $\epsilon$ for the marginal $\rho$ of $\Psi$. Put
$\lambda=\min(1,\sqrt\epsilon)$. Then
\begin{equation}\label{eq:overlap}
 I_A+I_C-I_{A\vee C}\le4\lambda S+4c(\lambda).
\end{equation}
\end{proposition}

\begin{proof}
Pull the extension $\Psi$ on the reference and $A\vee C$ back to
the reference and $\mathcal B_s$ in \eqref{eq:joint} by $\pi$.
Its $J$ values are unchanged. Indeed both states in each relative
entropy are supported on the same central quotient summand, and
the single-cap embeddings are normal isomorphisms.
Lemma~\ref{lem:lift} gives a comparison extension $\zeta$ on this
same algebra with exact marginal
$(\omega_A\otimes\omega_C)\circ\pi_{\rm sp}$ and half-norm distance
at most $\lambda$.

Let $z$ be the central projection on which $\pi_{\rm sp}$ is an
isomorphism. Since $\zeta$ assigns zero to $1\otimes(1-z)$,
positivity forces its whole extension to be supported on
$1\otimes z$. It descends to a normal extension on the spatial
product. The same quotient invariance of $J$ thus gives
$T(\zeta)\le0$ by Lemma~\ref{lem:T}. Apply \eqref{eq:Tcont} on the
common algebra, using monotonicity of $c$ and the fact that the
original reference is tracial. This proves \eqref{eq:overlap}.
\end{proof}

Only the comparison state has been passed to the spatial product.
In particular this step uses no identification of the physical
two-cap algebra with that product.

\Needspace{7\baselineskip}\section{Four caps and the spectral count}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Choose $0<r<\pi/4$, with $r=r(s)$ for $s\ge1$. Let $A,C$ be the
antipodal pair at $x,-x$ and take a second pair $B_1,B_2$ at
$y,-y$ with $y\perp x$. All four caps are mutually spacelike.
Define $a=4\pi E\cot r$.

First apply Proposition~\ref{prop:nested} to $A\subset C'$.
The generator of $C'$ is that of the concentric cap of radius
$\pi-r$ at $x$. Indeed cap duality follows here from geometric
modular action. The opposite cone algebra lies in the commutant,
is invariant under its geometric modular group, and has cyclic
vacuum. The vacuum-preserving conditional expectation onto this
subalgebra exists by Takesaki's theorem~\cite{tak} and acts on the
vacuum Hilbert space by projection onto its cyclic subspace, hence
by the identity. Separation gives equality of algebras. Therefore,
with $R=\tan(r/2)$,
\[
 K_{C'}-K_A=\pi(R^{-1}-R)(H+K)=4\pi\cot r\, L .
\]
Since $\operatorname{Tr}\rho L\le E$, duality of reference
information and the nested estimate imply
\[
 I_A+I_C\ge2S-a,\qquad I_{B_1}+I_{B_2}\ge2S-a .
\]
At least one $B_j$ has $I_{B_j}\ge S-a/2$. Its commutant contains
$A\vee C$, so $I_{A\vee C}\le I_{B_j'}\le S+a/2$. Subtracting gives
\begin{equation}\label{eq:duplicate}
 S-\tfrac32a\le I_A+I_C-I_{A\vee C}.
\end{equation}
No rotation invariance of the excited state was used.

To apply Proposition~\ref{prop:overlap}, set
\[
 r=\frac{\gamma_D}{B h_D(B)}.
\]
Choose $0<\gamma_D<1$ sufficiently small, independently of $E,Q$.
Indeed $\sqrt E+Q\le\sqrt{2B}$, and if $D=3$ then
\[
 Bp_2(r)^2=
 \gamma_D\frac{1+\log B+\log(1+\log B)+|\log\gamma_D|}
                    {1+\log B}
 \le\gamma_D(2+|\log\gamma_D|).
\]
For $D\ge4$, $Bp_d(r)^2=\gamma_D$. Thus the radius conditions and
$\epsilon\le1/64$ in \eqref{eq:product} hold simultaneously.
Combining \eqref{eq:overlap} and \eqref{eq:duplicate} with
$\lambda\le1/8$ yields the more explicit estimate
\[
 \log n=S\le3a+8c(1/8)
   \le \frac{12\pi}{\gamma_D}\,EBh_D(B)+8c(1/8).
\]
This holds for every finite orthonormal family in the spectral
subspace, proving the theorem.
\end{proof}

\head{Where the energy power enters.}
The modular comparison at a fixed angular radius costs order $E$.
To make the two-cap marginal close to a product uniformly over
the chosen states we reduced that radius to order $E^{-1}$ at
fixed $Q$ in $D\ge4$. This is the source of the second power of
energy. A stronger result on the physical thermal trace would
require further control of the state dependence or a different
comparison.

\clearpage
\Needspace{11\baselineskip}\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\bibitem{araki}
H. Araki, \emph{Relative entropy for states of von Neumann algebras II},
\pub{10.2977/PRIMS/1195190105}{Publ. Res. Inst. Math. Sci. \textbf{13}
(1977), 173--192}.

\bibitem{bc}
D. D. Blanco and H. Casini, \emph{Localization of negative energy and
the Bekenstein bound},
\pub{10.1103/PhysRevLett.111.221601}{Phys. Rev. Lett. \textbf{111}
(2013), 221601}. \arxiv{1309.1121}.

\bibitem{bgl}
R. Brunetti, D. Guido and R. Longo, \emph{Modular structure and duality
in conformal quantum field theory},
\pub{10.1007/BF02096738}{Commun. Math. Phys. \textbf{156} (1993),
201--219}. \arxiv{funct-an/9302008}.

\bibitem{bdl}
D. Buchholz, C. D'Antoni and R. Longo, \emph{Nuclearity and thermal
states in conformal field theory},
\pub{10.1007/s00220-006-0127-9}{Commun. Math. Phys. \textbf{270}
(2007), 267--293}. \arxiv{math-ph/0603083}.

\bibitem{cf}
F. Ceyhan and T. Faulkner, \emph{Recovering the QNEC from the ANEC},
\pub{10.1007/s00220-020-03751-y}{Commun. Math. Phys. \textbf{377}
(2020), 999--1045}. \arxiv{1812.04683}.

\bibitem{fa}
T. Faulkner, \emph{Proof of the QNEC, without assumptions and under
a weight}. \arxiv{2611.11920v1}.

\bibitem{haa}
U. Haagerup, \emph{The standard form of von Neumann algebras},
\pub{10.7146/math.scand.a-11606}{Math. Scand. \textbf{37} (1975),
271--283}.

\bibitem{hl}
S. Hollands and R. Longo, \emph{Bekenstein bound for approximately
local charged states},
\pub{10.1142/S0129055X24610087}{Rev. Math. Phys. \textbf{38}
(2026), 2461008}. \arxiv{2501.03849}.

\bibitem{longorel}
R. Longo, \emph{Axioms for relative entropy}. \arxiv{2611.21549}.

\bibitem{lx}
R. Longo and F. Xu, \emph{Relative entropy in CFT},
\pub{10.1016/j.aim.2018.08.015}{Adv. Math. \textbf{337} (2018),
139--170}. \arxiv{1712.07283}.

\bibitem{tak}
M. Takesaki, \emph{Conditional expectations in von Neumann algebras},
\pub{10.1016/0022-1236(72)90004-3}{J. Funct. Anal. \textbf{9} (1972),
306--321}.

\bibitem{winter}
A. Winter, \emph{Tight uniform continuity bounds for quantum entropies:
conditional entropy, relative entropy distance and energy constraints},
\pub{10.1007/s00220-016-2609-8}{Commun. Math. Phys. \textbf{347}
(2016), 291--313}. \arxiv{1507.07775}.

\bibitem{xu}
K. Xu, \emph{The chiral ring and the mass gap in four-dimensional
super Yang--Mills theory}. \arxiv{2612.20720}.
\end{thebibliography}
\end{document}